\documentclass[11pt]{article}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Optimal normal approximation for the quenched mean dimer count},
  pdfauthor={Yiheng Fang}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf 1}
\newcommand{\norm}[2]{\left\lVert #1\right\rVert_{#2}}
\newcommand{\gibbs}[2]{\left\langle #1\right\rangle_{#2}}
\DeclareMathOperator{\Var}{Var}
\newcommand{\dK}{d_{\mathrm K}}

\title{Optimal normal approximation for the\\ quenched mean dimer count}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Give the edges of a finite graph independent real weights with a common
nondegenerate law. Choose a matching with probability proportional to the
exponential of its total weight, and let \(F_G\) be its mean size conditional
on the weights. We prove that on graphs of bounded degree with \(m\) edges,
the variance of \(F_G\) is of order \(m\) and its standardized law has
Kolmogorov distance \(O(m^{-1/2})\) from the standard normal law.
The constants depend only on the degree bound and the weight law.
There are no moment or volume growth assumptions. The rate is sharp
even for disjoint edges with two-point weights. The main estimate bounds
in \(L^2\) the sum of absolute mixed resampling differences at a fixed
edge. We obtain it by summing perturbations on the tree of simple paths,
using separate activity thresholds to control the total mass at each
depth and the number of large perturbations.
\end{abstract}

\section{Introduction}

A matching in a graph \(G=(V,E)\) is a set of edges with pairwise disjoint
endpoints. Its edges are called dimers and its uncovered vertices monomers.
Assign independent weights \(W_e\) with common law \(\mu\) on \(\R\) to
the edges, and write \(a_e=\exp(W_e)\) for their activities. For a subgraph
\(H\) of \(G\), let \(\mathcal M(H)\) be its set of matchings and put
\[
 Z_H(t)=\sum_{M\in\mathcal M(H)} e^{t|M|}\prod_{e\in M}a_e,
 \qquad t\in\R.
\]
The empty matching contributes one. Write \(Z_H=Z_H(0)\) and let
\(\gibbs{\cdot}{H}\) denote expectation under the Gibbs measure assigning
mass \(Z_H^{-1}\prod_{e\in M}a_e\) to \(M\). We study the quenched mean
dimer count
\[
 F_H=\gibbs{|M|}{H}=\left.\frac{d}{dt}\log Z_H(t)\right|_{t=0}.
\]
Thus the matching has been averaged out and the randomness in \(F_H\)
comes entirely from the weights. We use \(\Prob,\E,\Var\) for probability,
expectation and variance over the weights and any auxiliary randomness.
For a real random variable \(Y\) write
\[
 \dK(Y,\Phi)=\sup_{z\in\R}\big|\Prob(Y\le z)-\Phi(z)\big|,
\]
where \(\Phi\) is the standard normal distribution function.

\begin{theorem}\label{thm:main}
Let \(2\le D<\infty\) and let \(\mu\) be a probability law on \(\R\)
that is not concentrated at one point. There are constants \(c,C>0\),
depending only on \(D\) and \(\mu\), such that every finite simple graph
\(G\) of maximum degree at most \(D\) with \(m=|E|\ge1\) satisfies
\begin{equation}\label{eq:main}
 cm\le \sigma_G^2:=\Var(F_G)\le Cm,
 \qquad
 \dK\left(\frac{F_G-\E F_G}{\sigma_G},\Phi\right)
 \le \frac{C}{\sqrt m}.
\end{equation}
If \(G\) consists of \(m\) disjoint edges and \(\mu\) is supported on
two points of positive mass, then
\[
 \dK\left(\frac{F_G-\E F_G}{\sigma_G},\Phi\right)
 \ge \frac{1}{8\sqrt m}.
\]
\end{theorem}

In particular the central limit theorem holds along every sequence with
a common degree bound and with the number of edges tending to infinity.
The graphs may have exponential volume growth. The theorem includes
atomic laws and laws with \(\E|W_e|^p=\infty\) for every \(p>0\).

\subsection{Related work}

Dey and Krishnan~\cite[Theorem~1.6]{DK} proved a central limit theorem
on cylinder graphs for the Gibbs mean number of monomers.\footnote{For
\cite{DK,LS,LRP}, theorem and section numbers refer to the arXiv
versions linked in the bibliography.} This quantity
equals \(|V|-2F_G\). Lam and Sen~\cite{LS} studied the disordered
monomer--dimer model on general graphs of bounded degree. Both works
also allow random weights on monomers. For independent standard Gaussian
edge weights, Lam and Sen proved a linear variance lower bound
\cite[Proposition~1.5]{LS} and obtained a central limit theorem under
uniformly subexponential volume growth and additional hypotheses
\cite[Corollary~1.6]{LS}. They asked whether the central limit theorem
extends to graphs of exponential volume growth and whether the variance
lower bound extends to non-Gaussian edge weights \cite[Section~4]{LS}.
Theorem~\ref{thm:main} answers both questions when the disorder is
confined to the edges and gives the optimal uniform rate in this setting.

\subsection{The main estimate}

Index the edges by \([m]=\{1,\ldots,m\}\). Given vectors \(X,X'\), let
\(X^A\) use the entries of \(X'\) on \(A\subseteq[m]\) and those of
\(X\) elsewhere. Write \(X^i=X^{\{i\}}\) and, for \(i\ne j\), set
\begin{align*}
 \Delta_i f &= f(X)-f(X^i),\\
 \Delta_{ij} f &= f(X)-f(X^i)-f(X^j)+f(X^{\{i,j\}}).
\end{align*}
Unless otherwise specified, \(X'\) is an independent copy of \(X\).
For \(F_G\) we take \(X=W\). Write \(\norm{U}{p}=(\E|U|^p)^{1/p}\).

\begin{proposition}\label{prop:mixed}
For each edge \(i\), one has \(|\Delta_i F_G|\le1\) and
\begin{equation}\label{eq:mixed}
 \norm{\sum_{j\ne i}|\Delta_{ij}F_G|}{2}\le A
\end{equation}
for some finite \(A=A(D,\mu)\) independent of \(G\) and \(i\).
\end{proposition}

The order of summation and estimation in \eqref{eq:mixed} is important.
An exponential bound on each perturbation in terms of distance can be
too weak to sum over an exponentially growing sphere. Instead we use
the recursion for monomer probabilities on the tree of simple paths.
At each node the absolute values of the partial derivatives in logarithmic
coordinates sum to the probability that the vertex is covered. This
gives a way to control an entire generation of the tree at once.

Section~\ref{sec:deletion} expresses the change at one edge in terms of two
such trees. In Section~\ref{sec:perturb} we first choose an activity
threshold that ensures decay of the total mass transmitted to depth \(n\).
This determines the moment order needed to control the largest number
of exceptional edges at any node of that generation. We can then choose
a second, higher threshold to obtain that moment bound. An exceptional
edge may cause an arbitrarily large change in a log probability, so we
truncate the change before summing.

Estimate~\eqref{eq:mixed} enters twice more. In Section~\ref{sec:variance}
it allows us to convert a lower bound on the sum of the mean square
first differences into a lower bound on the variance. In
Section~\ref{sec:normal} it controls the variances of two conditional
expectations in a normal approximation bound. Section~\ref{sec:end} completes
the proof and establishes sharpness.

\section{Vertex deletion and the response at one edge}\label{sec:deletion}

We may replace \(D\) by its ceiling. All derivatives in the proof are
taken at fixed, finite weights. Write \(H-v\) for the graph obtained by
deleting \(v\) and its incident edges, and \(H\setminus i\) for deletion
of the edge \(i\) alone. For \(v\in V(H)\) define
\[
 x_{H,v}(t)=\frac{Z_{H-v}(t)}{Z_H(t)},\qquad
 x_{H,v}=x_{H,v}(0),\qquad
 d_{H,v}=-\left.\frac{d}{dt}\log x_{H,v}(t)\right|_{t=0}.
\]
Thus \(x_{H,v}\) is the probability that \(v\) is a monomer and
\(d_{H,v}=F_H-F_{H-v}\). Partitioning matchings according to the edge
covering \(v\), if any, gives
\begin{equation}\label{eq:rec}
 x_{H,v}(t)=
 \left(1+\sum_{u\sim_H v}e^t a_{vu} x_{H-v,u}(t)\right)^{-1}.
\end{equation}
Iterating \eqref{eq:rec} produces the path tree rooted at \((H,v)\).
Its nodes are the simple paths in \(H\) starting at \(v\), including
the trivial path. At a node with last vertex \(w\) the current graph
is \(H\) with all earlier vertices on the path deleted. Each child
extends the path by one edge in this graph. For background on path
trees and the use of this recursion in counting matchings, see
Godsil~\cite{Godsil} and Bayati et al.~\cite{BGKNT}.

At a node \(s\) write \(x_s,d_s\) for the two quantities in its current
graph, and \(c\succ s\) for an immediate child. Denote the activity of
the edge leading to \(c\) by \(a_c\). Differentiating \eqref{eq:rec} gives
\begin{equation}\label{eq:p}
 p_c=x_s a_c x_c,\qquad
 \sum_{c\succ s}p_c=1-x_s,\qquad
 d_s=\sum_{c\succ s}p_c(1-d_c).
\end{equation}
In particular \(p_c\) is the Gibbs probability of using that edge in
the current graph. At a leaf \(x_s=1\) and \(d_s=0\). Induction gives
\begin{equation}\label{eq:range}
 0<x_s\le1,\qquad 0\le d_s\le1.
\end{equation}
Distinct nodes can use the same original edge, so their values can be
dependent.

Now fix \(i=uv\) and put \(H=G\setminus i\). Use subscripts \(1,2\)
for the roots \((H,u)\) and \((H-u,v)\), respectively. Define
\[
 b_i=x_1x_2,\qquad B_i=1-d_1-d_2,\qquad
 \ell(w)=\frac{e^w}{1+e^w}.
\]
Both \(b_i\) and \(B_i\) depend only on weights other than \(W_i\),
with \(0<b_i\le1\) and \(|B_i|\le1\). Since the product \(x_1(t)x_2(t)\)
equals \(Z_{H-u-v}(t)/Z_H(t)\), separating the matchings that contain
\(i\) gives
\[
 Z_G(t)=Z_H(t)\big(1+e^t a_i x_1(t)x_2(t)\big).
\]
Taking the logarithmic derivative at zero and then differentiating
with respect to \(W_i\) yields
\begin{equation}\label{eq:edge}
 \begin{aligned}
 F_G &= F_H+B_i\ell(W_i+\log b_i),\\
 \partial_{W_i}F_G &= B_i\ell'(W_i+\log b_i).
 \end{aligned}
\end{equation}
In particular, changing \(W_i\) to any real value changes \(F_G\) by
at most one. The coefficient \(B_i\) is the difference between the
conditional mean sizes given that \(i\) is present and absent. It can
be negative, for instance at the middle edge of a three-edge path when
the other two activities both exceed one.

\section{Summing perturbations on the path tree}\label{sec:perturb}

Fix a deterministic root \((H,v)\) with \(H\subseteq G\). We shall bound
the aggregate change of \(\log x_{H,v}\) and \(d_{H,v}\) under separate
replacements of the individual edge weights. We use only the original
activities in \(G\) to determine which vertices provide contraction,
even at nodes where some incident edges have been deleted.

\subsection{Total mass at a fixed depth}

For \(K\ge1\) call a vertex \emph{good at \(K\)} if all its incident
activities are at most \(K\), and \emph{bad at \(K\)} otherwise. Put
\[
 h_K=\Prob(a_e>K),\qquad q_K=\frac{DK}{1+DK},\qquad L_K=\log(1+DK).
\]
At any node whose last vertex is good at \(K\), \eqref{eq:rec} gives
\(1-x_s\le q_K<1\) and \(-\log x_s\le L_K\).

For every deterministic set \(U\) of at most \(n\) distinct vertices,
where \(n\ge1\),
\begin{equation}\label{eq:bad}
 \Prob\big(\text{at least \(n/2\) vertices in \(U\) are bad at \(K\)}\big)
 \le 2^{Dn}h_K^{n/4}.
\end{equation}
Indeed, among at most \(Dn\) edges incident to \(U\), at least
\(\lceil n/4\rceil\) must have activity above \(K\), since each edge
meets at most two vertices of \(U\). Independence and a union bound
over subsets of this size give \eqref{eq:bad}.

Write \(|s|\) for the depth of \(s\), and let \(P_s\) be the product
of the coefficients \(p_c\) along the path from the root to \(s\),
with \(P_{\mathrm{root}}=1\). Set
\[
 S_n=\sum_{|s|=n}P_s.
\]
By \eqref{eq:p}, \(S_n\le1\) for every \(n\). Choose \(K_0\ge1\)
so large that \(D2^D h_{K_0}^{1/4}\le1/2\). This is possible since
the activities are finite almost surely.

\begin{lemma}\label{lem:mass}
For \(\rho=\max\{q_{K_0}^{1/2},2^{-1/4}\}<1\) and every \(n\ge0\),
\[
 \norm{S_n}{4}\le 2^{1/4}\rho^n.
\]
\end{lemma}

\begin{proof}
For \(n\ge1\), apply \eqref{eq:bad} to the first \(n\) vertices of each
path of length \(n\), excluding the final vertex. There are at most
\(D^n\) paths. Except on an event of probability at most \(2^{-n}\),
each path has at least \(n/2\) good vertices at \(K_0\) among those
first \(n\) vertices.

At every nonleaf \(s\), normalize the outgoing coefficients by dividing
by \(1-x_s\). The products of the normalized coefficients sum to at
most one at depth \(n\), since a path can terminate earlier. When each
path has at least \(n/2\) good vertices among the first \(n\), restoring
the outgoing sums multiplies each product by at most \(q_{K_0}^{n/2}\). Thus
\(\E S_n^4\le q_{K_0}^{2n}+2^{-n}\). The bound also holds at depth zero
since \(S_0=1\).
\end{proof}

\subsection{Edges that can cause a large change}

We now fix the parameters for the rest of this section. Choose a finite
\(r\ge4\) large enough that \(\rho D^{1/r}<1\), and then choose
\(0<\varepsilon<1\) and \(\eta>0\) small enough that
\begin{equation}\label{eq:par}
 \lambda=(1+\eta)e^{2\varepsilon}
 \quad\text{satisfies}\quad \lambda\rho D^{1/r}<1.
\end{equation}
Choose a second threshold \(K\ge K_0\) and then an integer \(k\ge1\)
so that
\begin{equation}\label{eq:cut}
 D(2^D h_K^{1/4})^{1/r}<1,\qquad
 L_K q_K^{k-1}\le\varepsilon.
\end{equation}
The first choice is possible because \(h_K\to0\), and the second
because \(q_K<1\) for the chosen \(K\). Increasing \(K\) here leaves
\(\rho\) unchanged.

For \(w\in V\), let \(\mathcal E(w)\) be the set of edges incident to the
last vertex of some simple path in \(G\) starting at \(w\) with fewer
than \(k\) good \emph{internal} vertices at \(K\). The path of length
zero is allowed, so \(\mathcal E(w)\) contains all edges incident to \(w\).
Write \(N(w)=|\mathcal E(w)|\).

\begin{lemma}\label{lem:count}
There exists \(C_0=C_0(D,\mu)<\infty\) such that
\(\norm{N(w)}{r}\le C_0\) for every \(G\) and \(w\).
\end{lemma}

\begin{proof}
A path of length \(n\ge2k\) contributing to \(\mathcal E(w)\) has at
least \((n-1)-(k-1)=n-k\ge n/2\) bad internal vertices. Apply
\eqref{eq:bad} to its \(n-1\) internal vertices. Each path contributes
at most \(D\) edges, so the triangle inequality in \(L^r\) applied to
the path indicators gives
\[
 \norm{N(w)}{r}
 \le D\sum_{0\le n<2k}D^n
    +D\sum_{n\ge2k}D^n\big(2^{Dn}h_K^{n/4}\big)^{1/r}.
\]
The second series converges by \eqref{eq:cut}.
\end{proof}

\subsection{Propagation of a single change}

Let \(w_s\) denote the last vertex at node \(s\) and put \(y_s=\log x_s\).
Fix an arbitrary real replacement value for each weight. Write
\(\delta_j\) for the value after replacing \(W_j\) alone minus the original
value. All occurrences of \(j\) in the path tree use the same replacement.
For each node set
\[
 R_s(j)=\min\{1,|\delta_j y_s|\}+\eta|\delta_j d_s|,
 \qquad U_s=\sum_{j\in E}R_s(j).
\]

\begin{lemma}\label{lem:prop}
For every node \(s\) and every choice of replacement values,
\begin{equation}\label{eq:prop}
 U_s\le (1+\eta)N(w_s)+\lambda\sum_{c\succ s}p_c U_c,
\end{equation}
where the \(p_c\) are evaluated at the original weights.
\end{lemma}

\begin{proof}
Fix \(j\notin\mathcal E(w_s)\). We first prove that
\begin{equation}\label{eq:small}
 |\delta_j y_c|\le\varepsilon\qquad(c\succ s).
\end{equation}
At any node \(a\) where \(j\) is not an outgoing edge, the function of
the child log probabilities is
\[
 y_a=-\log\left(1+\sum_{b\succ a}a_b e^{y_b}\right).
\]
Its partial derivatives are \(-p_b\). On the segment between the original
and changed vectors, all child log probabilities are nonpositive. Hence
the sum of the absolute partial derivatives is at most one, and at most
\(q_K\) if \(w_a\) is good at \(K\). Thus \(|\delta_j y_a|\) is at most
the maximum absolute child change times the corresponding bound. At a
good vertex with unchanged outgoing activities we also have
\(|\delta_j y_a|\le L_K\), because both values lie in \([-L_K,0]\).

Start at a child \(c\) with nonzero change. Until we reach a node with
\(j\) outgoing, follow a child of maximum absolute change. Each such
change is nonzero by the preceding inequality, so this procedure must
reach a node with \(j\) outgoing, since the tree is finite and a leaf
has constant value. The resulting path from \(s\) to that node is simple
in \(G\). As \(j\notin\mathcal E(w_s)\), it has at least \(k\) good
internal vertices. At the last good internal vertex the change is at
most \(L_K\). Between there and \(c\), the earlier good internal vertices
supply at least \(k-1\) factors of \(q_K\). This proves \eqref{eq:small}
by \eqref{eq:cut}.

At \(s\) the outgoing activities are unchanged. For \(0\le u\le1\) set
\[
 y_c(u)=y_c+u\delta_j y_c,\qquad
 d_c(u)=d_c+u\delta_j d_c,\qquad
 p_c(u)=\frac{a_c e^{y_c(u)}}{1+\sum_{b\succ s}a_b e^{y_b(u)}}.
\]
By \eqref{eq:small}, the numerator increases by at most a factor
\(e^\varepsilon\) and the denominator stays at least \(e^{-\varepsilon}\)
times its original value. Consequently
\begin{equation}\label{eq:logchange}
 p_c(u)\le e^{2\varepsilon}p_c,\qquad
 |\delta_j y_s|\le e^{2\varepsilon}\sum_{c\succ s}p_c|\delta_j y_c|.
\end{equation}
To estimate the change of \(d_s\), put
\(g(u)=\sum_{c\succ s}p_c(u)(1-d_c(u))\).
By \eqref{eq:p} and \eqref{eq:range}, \(0\le g(u)\le1\) and
\(g(1)-g(0)=\delta_j d_s\). Differentiation gives
\[
 g'(u)=\sum_{c\succ s}p_c(u)
 \big[(1-d_c(u)-g(u))\delta_j y_c-\delta_j d_c\big].
\]
Since \(|1-d_c(u)-g(u)|\le1\), integration gives
\[
 |\delta_j d_s|\le e^{2\varepsilon}\sum_{c\succ s}p_c
                   \big(|\delta_j y_c|+|\delta_j d_c|\big).
\]
Combining this with \eqref{eq:logchange} and using
\(|\delta_j y_c|\le\varepsilon<1\) yields
\[
 R_s(j)\le\lambda\sum_{c\succ s}p_c R_c(j).
\]
For \(j\in\mathcal E(w_s)\) the truncation and \eqref{eq:range} give
\(R_s(j)\le1+\eta\). Summing over \(j\) proves \eqref{eq:prop}.
\end{proof}

\subsection{From the root to mixed differences}

Let \(M_n=\max_{|s|=n}N(w_s)\), with empty maximum zero.
Iterating \eqref{eq:prop} from Lemma~\ref{lem:prop} down the finite
tree gives
\begin{equation}\label{eq:root}
 U_{\mathrm{root}}
 \le(1+\eta)\sum_{n\ge0}\lambda^n\sum_{|s|=n}P_s N(w_s)
 \le(1+\eta)\sum_{n\ge0}\lambda^n S_n M_n.
\end{equation}
Since \(M_n^r\le\sum_{|s|=n}N(w_s)^r\),
Lemma~\ref{lem:count} gives \(\norm{M_n}{4}\le\norm{M_n}{r}\le C_0D^{n/r}\).
By H\"older's inequality, Lemma~\ref{lem:mass} and \eqref{eq:par},
\begin{equation}\label{eq:U}
 \begin{aligned}
 \norm{U_{\mathrm{root}}}{2}
 &\le (1+\eta)\sum_{n\ge0}\lambda^n\norm{S_n}{4}\norm{M_n}{4}\\
 &\le (1+\eta)2^{1/4} C_0
       \sum_{n\ge0}(\lambda\rho D^{1/r})^n<\infty.
 \end{aligned}
\end{equation}
This use of H\"older's inequality allows arbitrary dependence between
the mass \(S_n\) and the maximum \(M_n\). The majorant in \eqref{eq:root}
depends only on the original weights, so the estimate also holds for
random replacement values.

\begin{proof}[Proof of Proposition~\ref{prop:mixed}]
The first assertion follows from \eqref{eq:edge}. With the two roots
associated to \(i\) in Section~\ref{sec:deletion}, we have
\[
 \Delta_i F_G=B_i H_i(y_1+y_2),\qquad
 H_i(u)=\ell(W_i+u)-\ell(W'_i+u).
\]
Since \(|H_i|\le1\) and \(|H_i'|\le1/2\), changing one argument at a time
gives, for all \(u,a,b\in\R\),
\[
 |H_i(u+a+b)-H_i(u)|
 \le 2\big(\min\{1,|a|\}+\min\{1,|b|\}\big).
\]
For \(j\ne i\), replacing \(W_j\) leaves the function \(H_i\) unchanged
and changes \(B_i\) by at most \(|\delta_j d_1|+|\delta_j d_2|\).
Thus
\[
 |\Delta_{ij}F_G|\le(2+\eta^{-1})\big(R_1(j)+R_2(j)\big).
\]
Summing over \(j\ne i\) and applying \eqref{eq:U} at both roots proves
\eqref{eq:mixed}.
\end{proof}

\section{Variance over the disorder}\label{sec:variance}

\subsection{First and second differences}

For a square integrable function \(f=f(X)\) of \(m\) independent
coordinates, define
\[
 I_1(f)=\frac12\sum_i\E(\Delta_i f)^2,\qquad
 I_2(f)=\frac14\sum_{i\ne j}\E(\Delta_{ij} f)^2,
\]
where the second sum runs over ordered pairs and \(X'\) is an independent
copy. We record two consequences of the orthogonal decomposition on a
product space.

\begin{lemma}\label{lem:prod}
Writing \(I_k=I_k(f)\), we have
\begin{equation}\label{eq:varineq}
 \Var(f)\le I_1,\qquad I_1^2\le\Var(f)(I_1+I_2).
\end{equation}
\end{lemma}

\begin{proof}
Let \(P_i\) integrate out coordinate \(i\) alone. Expanding the product
of the identities \(I=(I-P_i)+P_i\) for these commuting orthogonal
projections gives the Hoeffding decomposition
\[
 f=\sum_{S\subseteq[m]}f_S,\qquad
 f_S=\left(\prod_{i\in S}(I-P_i)\right)
     \left(\prod_{i\notin S}P_i\right)f.
\]
Distinct terms are orthogonal, since in a coordinate of the symmetric
difference one term is centered and the other is constant. We have
\(f_\varnothing=\E f\). Conditional on all other coordinates, the mean
square difference of two independent copies is twice the conditional
variance. Hence
\[
 \E(\Delta_i f)^2=2\norm{(I-P_i)f}{2}^2,\qquad
 \E(\Delta_{ij} f)^2=4\norm{(I-P_i)(I-P_j)f}{2}^2.
\]
The second identity follows by applying the first in \(j\) and then
in \(i\), using that \(P_j\) commutes with \(\Delta_i\) for \(i\ne j\).
Writing \(v_S=\E f_S^2\), we obtain
\[
 \Var(f)=\sum_{S\ne\varnothing}v_S,\qquad
 I_1=\sum_{S\ne\varnothing}|S|v_S,\qquad
 I_1+I_2=\sum_{S\ne\varnothing}|S|^2v_S.
\]
The first inequality follows from \(|S|\ge1\) and the second from
Cauchy--Schwarz.
\end{proof}

From now on take \(f=F_G\), which lies in \([0,m]\).
Proposition~\ref{prop:mixed} gives
\begin{equation}\label{eq:upperI}
 I_1\le\frac m2,\qquad
 I_2\le\frac14\sum_i\E\left(\sum_{j\ne i}|\Delta_{ij}F_G|\right)^2
 \le\frac{mA^2}{4}.
\end{equation}
By Lemma~\ref{lem:prod} it remains to give a linear lower bound on
\(I_1\). We do this in two steps.

\subsection{A lower bound on thermal fluctuations}

At fixed weights let \(V_{\mathrm{th}}=\gibbs{(|M|-F_G)^2}{G}\) be the
thermal variance. Because \(t\) adds the same shift to all edge weights,
\eqref{eq:edge} gives
\begin{equation}\label{eq:thermal}
 V_{\mathrm{th}}
 =\left.\frac{d^2}{dt^2}\log Z_G(t)\right|_{t=0}
 =\sum_i\partial_{W_i}F_G
 =\sum_i B_i\ell'(W_i+\log b_i).
\end{equation}
We adapt the conditioning argument of Lam and Sen
\cite[Section~3.4, proof of Proposition~1.5]{LS}.

\begin{lemma}\label{lem:thermal}
There is a constant \(c_0=c_0(D,\mu)>0\) such that
\(\E V_{\mathrm{th}}\ge c_0m\).
\end{lemma}

\begin{proof}
Choose a deterministic matching \(J\) of size at least \(m/(2D-1)\)
by greedily selecting edges. Each step discards at most \(2D-1\) edges,
including the selected edge. Condition under the Gibbs measure on
\(M\setminus J\). An edge \(i\in J\) is available if neither endpoint is
covered by \(M\setminus J\). All subsets of available edges are feasible
and their weights factor, so the available edges are included independently
with probabilities \(\ell(W_i)\). The remaining edges of \(J\) are absent.
The conditional variance formula yields
\begin{align*}
 V_{\mathrm{th}}
 &\ge\sum_{i\in J}\ell'(W_i)
                 \gibbs{\ind_{\{i\text{ is available}\}}}{G}\\
 &\ge\sum_{i=uv\in J}\ell'(W_i)x_{G,u}x_{G-u,v}.
\end{align*}
Indeed \(\ell'(w)=\ell(w)(1-\ell(w))\), and the probability that
\(u,v\) are both monomers is \(Z_{G-u-v}/Z_G=x_{G,u}x_{G-u,v}\).
This event implies availability.

Choose a finite \(T>0\) with \(p=\mu([-T,T])>0\). For each \(i=uv\in J\),
with probability at least \(p^{2D-1}\), all weights incident to either
endpoint lie in \([-T,T]\). On this event the two monomer probabilities
are each at least \((1+De^T)^{-1}\) by \eqref{eq:rec}. Taking expectations
proves the claim with
\[
 c_0=\frac{p^{2D-1}\min_{|w|\le T}\ell'(w)}
              {(2D-1)(1+De^T)^2}>0.\qedhere
\]
\end{proof}

\subsection{From derivatives to resampling}

By \eqref{eq:thermal}, Lemma~\ref{lem:thermal} and \(0<\ell'\le1\),
\[
 \sum_i\E|B_i|\ge c_0m.
\]
This bound allows either sign of the individual responses. We next
restrict to environments in which a fixed separation of two possible
weights gives a uniform separation of their inclusion probabilities.

Choose \(K_*\ge1\) so large that \(2D h_{K_*}\le c_0/2\). For \(i=uv\)
let \(C_i\) be the event that all edges other than \(i\) incident to
\(u\) or \(v\) have activities at most \(K_*\). Since \(|B_i|\le1\)
and \(\Prob(C_i^c)\le2D h_{K_*}\),
\begin{equation}\label{eq:goodB}
 \sum_i\E[|B_i|\ind_{C_i}]\ge c_0m/2,\qquad
 b_i\ge b_*:=(1+DK_*)^{-2}\quad\text{on }C_i.
\end{equation}
The latter inequality follows by applying \eqref{eq:rec} at the two
roots in the graph with \(i\) deleted.

By nondegeneracy there exist finite \(s<t\) with
\(\alpha=\mu((-\infty,s])>0\) and \(\beta=\mu([t,\infty))>0\).
Strict monotonicity and continuity of \(\ell\) give
\[
 \gamma=\min_{b_*\le b\le1}
     \big(\ell(t+\log b)-\ell(s+\log b)\big)>0.
\]
Conditional on the weights other than \(W_i\), the probability that one
of \(W_i,W'_i\) is at most \(s\) and the other at least \(t\) is
\(2\alpha\beta\). On this event and \(C_i\), formula~\eqref{eq:edge}
gives \(|\Delta_i F_G|\ge\gamma|B_i|\). Thus by Cauchy--Schwarz and
\eqref{eq:goodB},
\begin{align*}
 I_1
 &\ge\alpha\beta\gamma^2\sum_i\E[B_i^2\ind_{C_i}]\\
 &\ge\frac{\alpha\beta\gamma^2}{m}
       \left(\sum_i\E[|B_i|\ind_{C_i}]\right)^2
 \ge c_1m,\qquad c_1=\alpha\beta\gamma^2 c_0^2/4.
\end{align*}
Combining \eqref{eq:varineq} and \eqref{eq:upperI} proves
\begin{equation}\label{eq:variance}
 \frac{c_1^2}{1/2+A^2/4}\,m
 \le\frac{I_1^2}{I_1+I_2}\le\Var(F_G)\le I_1\le m/2.
\end{equation}

\section{Normal approximation on a product space}\label{sec:normal}

We use Chatterjee's covariance identity \cite[Lemma~2.3]{Chatterjee}
and the Kolmogorov distance argument of Lachi\`eze-Rey and Peccati
\cite[Theorem~4.2]{LRP}. We give the details to show how to apply
\eqref{eq:mixed} when some coordinates have already been replaced.

\begin{lemma}\label{lem:normal}
Let \(X\) have \(m\) independent coordinates and let \(f=f(X)\) be
centered with \(0<\sigma^2=\E f^2<\infty\). Suppose that for each \(i\),
\[
 |\Delta_i f|\le1\quad\text{almost surely},\qquad
 \norm{\sum_{j\ne i}|\Delta_{ij} f|}{2}\le A.
\]
Then for an absolute constant \(C\),
\begin{equation}\label{eq:normal}
 \dK(f/\sigma,\Phi)
 \le C\left(\frac{(1+A)\sqrt m}{\sigma^2}+\frac{m}{\sigma^3}\right).
\end{equation}
\end{lemma}

\begin{proof}
For \(B\subseteq[m]\) and \(j\notin B\) write
\[
 D_j^B=f(X^B)-f(X^{B\cup\{j\}}),\qquad
 D_j=D_j^\varnothing,\qquad
 \kappa_B=\frac{|B|!(m-1-|B|)!}{m!}.
\]
All \(D_j^B\) have absolute value at most one almost surely by their
marginal laws. In a uniform ordering of \([m]\), the probability that
the set preceding \(j\) is exactly \(B\) equals \(\kappa_B\).
In particular \(\sum_{B:j\notin B}\kappa_B=1\). Write \(\sum_{j,B}\)
for summation over all pairs with \(j\notin B\).

\smallskip
\noindent\emph{The covariance identity.}
For every square integrable \(g=g(X)\),
\begin{equation}\label{eq:cov}
 \E[g(X)f(X)]=\frac12\sum_{j,B}\kappa_B
                         \E[\Delta_j g\,D_j^B].
\end{equation}
Indeed, by centering and independence we may replace \(f(X)\) on the
left by \(f(X)-f(X')\). Telescope this difference by replacing coordinates
in a uniform random order independent of \(X,X'\). Averaging over the
order gives \(\sum_{j,B}\kappa_B\E[g(X)D_j^B]\). Swapping \(X_j,X'_j\)
preserves the law, reverses \(D_j^B\) and takes \(g(X)\) to \(g(X^j)\).
Averaging the two expressions gives \eqref{eq:cov}.

For either \(\psi(u)=u\) or \(\psi(u)=|u|\), set
\[
 T_\psi=\frac12\sum_{j,B}\kappa_B D_j\psi(D_j^B),
 \qquad H_\psi=\E[T_\psi\mid X].
\]
Write \(T,H\) for the identity choice and \(T_*,H_*\) for the absolute
value choice. By \eqref{eq:cov} with \(g=f\), \(\E T=\sigma^2\).
The coordinate swap above reverses \(D_j\) and preserves \(|D_j^B|\),
so \(\E T_*=0\).

\smallskip
\noindent\emph{Variances of the conditional expectations.}
We claim that for both choices of \(\psi\),
\begin{equation}\label{eq:varH}
 \Var(H_\psi)\le\frac m2(1+A)^2.
\end{equation}
Take a third independent copy \(X''\) and write \(\nabla_i\) for the
difference obtained by replacing \(X_i\) by \(X_i''\), keeping \(X'\)
fixed. Integrating out the same \(X'\) in the two evaluations gives
\[
 \nabla_i H_\psi=\E[\nabla_i T_\psi\mid X,X''],
 \qquad
 \norm{\nabla_i H_\psi}{2}\le\norm{\nabla_i T_\psi}{2}.
\]
The terms with \(j=i\) contribute at most one in absolute value to
\(\nabla_i T_\psi\), including the factor \(1/2\). For \(j\ne i\),
boundedness of the factors and the Lipschitz property of \(\psi\) give
\[
 \big|\nabla_i\big(D_j\psi(D_j^B)\big)\big|
 \le|\nabla_iD_j|+|\nabla_iD_j^B|.
\]
Summing the first terms with weights \(\kappa_B\) gives
\(\sum_{j\ne i}|\nabla_iD_j|\). Its \(L^2\) norm is at most \(A\)
by using the replacement vector with entry \(X_i''\) at \(i\) and
entries \(X_j'\) elsewhere.

The second terms vanish when \(i\in B\). For each fixed \(B\) avoiding
\(i\), we have
\begin{equation}\label{eq:hybrid}
 \norm{\sum_{\substack{j\notin B\\ j\ne i}}|\nabla_iD_j^B|}{2}\le A.
\end{equation}
Indeed take \(X^B\) as base vector. An independent replacement vector
with the same law is given by
\[
 \widetilde X_j=
 \begin{cases}
 X_i'',& j=i,\\
 X_j,& j\in B,\\
 X'_j,& j\notin B,\ j\ne i.
 \end{cases}
\]
For this pair the sum in \eqref{eq:hybrid} is a subsum of the sum of
absolute mixed differences at \(i\). Grouping by \(B\) before taking
norms therefore bounds the second contribution, before the factor
\(1/2\), by \(A\sum_{B:i\notin B}\kappa_B=A\). We obtain
\(\norm{\nabla_i T_\psi}{2}\le1+A\). Applying the first inequality of
\eqref{eq:varineq} to \(H_\psi\) proves \eqref{eq:varH}.

\smallskip
\noindent\emph{The indicator test.}
Put \(Y=f(X)/\sigma\), fix \(z\in\R\), and set
\(h(w)=\ind_{\{w\le z\}}\), \(J(w)=1-h(w)\). Define
\begin{align*}
 g_z(w)&=e^{w^2/2}\int_{-\infty}^w(h(u)-\Phi(z))e^{-u^2/2}\,du,\\
 G_z(w)&=w g_z(w)+h(w)-\Phi(z).
\end{align*}
The function \(g_z\) is locally absolutely continuous with derivative
\(G_z\) away from \(z\). The formula for \(G_z\) also fixes its value at
\(z\), which matters when \(Y\) has an atom there. The integral over the
whole line is zero. Using the left tail for \(w\le0\) and the right tail
for \(w\ge0\), we obtain
\[
 |g_z(w)|\le\int_0^\infty e^{-|w|u-u^2/2}\,du\le\sqrt{\pi/2},
 \qquad |w g_z(w)|\le1.
\]
The second bound follows by dropping \(e^{-u^2/2}\) for \(w\ne0\).
Thus \(|G_z|\le2\) and \(g_z\) is \(2\)-Lipschitz. For \(w,v\in\R\),
\begin{equation}\label{eq:remainder}
 \begin{aligned}
 &|g_z(w)-g_z(v)-(w-v)G_z(w)|\\
 &\hspace{12mm}\le C(1+|w|)|w-v|^2
                      +|w-v|\,|J(w)-J(v)|.
 \end{aligned}
\end{equation}
Indeed, for \(u\) between \(w\) and \(v\),
\[
 |u g_z(u)-w g_z(w)|\le(\sqrt{\pi/2}+2|w|)|u-w|,
 \qquad |J(u)-J(w)|\le |J(v)-J(w)|.
\]
Integrating gives \eqref{eq:remainder}, including when an endpoint
equals \(z\).

Apply \eqref{eq:cov} with \(g(X)=g_z(Y)\) and divide by \(\sigma\).
For \(Y^j=f(X^j)/\sigma\), we have \(Y-Y^j=D_j/\sigma\). Hence
\[
 \E[Yg_z(Y)]=\frac1{2\sigma}\sum_{j,B}\kappa_B
       \E\big[(g_z(Y)-g_z(Y^j))D_j^B\big].
\]
The linear term in \eqref{eq:remainder} contributes
\(\sigma^{-2}\E[G_z(Y)T]\). The quadratic error contributes at most
\(Cm/\sigma^3\), since \(|D_j|,|D_j^B|\le1\), \(\E|Y|\le1\), and
\(\sum_{j,B}\kappa_B=m\). The remaining error is bounded in absolute
value by
\begin{align*}
 &\frac1{2\sigma^2}\sum_{j,B}\kappa_B
   \E\big[(J(Y)-J(Y^j))D_j |D_j^B|\big]\\
 &\qquad=\frac{2}{\sigma^2}\E[J(Y)T_*]
 =\frac{2}{\sigma^2}\E[J(Y)H_*]
 \le\frac{2}{\sigma^2}\sqrt{\Var(H_*)}.
\end{align*}
Here monotonicity of \(J\) gives
\((J(Y)-J(Y^j))D_j=|J(Y)-J(Y^j)|\,|D_j|\).
The first equality follows by swapping \(X_j,X'_j\) in the term
containing \(J(Y^j)\), and the inequality uses \(\E H_*=0\).

Finally, \(\Prob(Y\le z)-\Phi(z)=\E[G_z(Y)-Yg_z(Y)]\).
After conditioning the linear term on \(X\), we obtain
\begin{align*}
 |\Prob(Y\le z)-\Phi(z)|
 &\le \big|\E[G_z(Y)(1-H/\sigma^2)]\big|
       +\frac{2\sqrt{\Var(H_*)}}{\sigma^2}+\frac{Cm}{\sigma^3}\\
 &\le\frac{2}{\sigma^2}
       \big(\sqrt{\Var(H)}+\sqrt{\Var(H_*)}\big)+\frac{Cm}{\sigma^3},
\end{align*}
since \(|G_z|\le2\) and \(\E H=\sigma^2\). Substituting
\eqref{eq:varH} proves \eqref{eq:normal} uniformly in \(z\).
\end{proof}

\section{Proof of the theorem and sharpness}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The variance bounds follow from \eqref{eq:variance}. Apply
Lemma~\ref{lem:normal} to \(f=F_G-\E F_G\). Proposition~\ref{prop:mixed}
gives its difference bounds with \(A=A(D,\mu)\), and
\(\sigma_G^2\ge cm\) by \eqref{eq:variance}. Thus each term on the
right of \eqref{eq:normal} is at most a constant depending only on
\(D,\mu\) times \(m^{-1/2}\). This proves \eqref{eq:main}.

For the lower bound let \(G\) consist of \(m\) disjoint edges and let
the two possible weights be \(s<t\), of probabilities \(1-p,p\) with
\(0<p<1\). The Gibbs measure factors over the edges, so
\[
 F_G=\sum_{i=1}^m\ell(W_i)
     =m\ell(s)+(\ell(t)-\ell(s))B,\qquad B\sim\mathrm{Binomial}(m,p).
\]
Since \(\Var(B)=mp(1-p)\le m/4\), Chebyshev's inequality gives
\(\Prob(|B-mp|<\sqrt m)\ge3/4\). The interval contains at most
\(2\sqrt m+1\le3\sqrt m\) integers. Some atom therefore has mass at
least \(1/(4\sqrt m)\), which the affine transformation and subsequent
standardization preserve. If \(H\) is the distribution function of the
standardized variable and \(z\) is the location of this atom, continuity
of \(\Phi\) gives
\[
 \frac{1}{4\sqrt m}\le H(z)-H(z^-)
 \le |H(z)-\Phi(z)|+|H(z^-)-\Phi(z)|
 \le 2\sup_{x\in\R}|H(x)-\Phi(x)|.
\]
This gives the asserted lower bound.
\end{proof}

\bibliographystyle{plain}
\bibliography{refs}

\end{document}